\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,graphicx,booktabs}
\definecolor{ink}{RGB}{17,67,96}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Four reversals in minimax-regret demand for a binary prediction experiment},pdfauthor={Atsuo Sadahiro}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Int}{\mathcal I}
\newcommand{\dd}{\mathcal D}
\begin{document}
\begin{center}
{\bfseries\LARGE\color{ink} Four reversals in minimax-regret demand\\[4pt] for a binary prediction experiment\par}
\medskip
{\large Atsuo Sadahiro}\quad\href{https://orcid.org/0009-0007-0245-0426}{\small 0009-0007-0245-0426}
\end{center}
\begin{abstract}
A predictor knows only the mean of a prior and can buy a batch of paired binary observations. An oracle knows the prior and faces the same purchase decision. As the mean tends to zero, we characterize the prices at which every minimax-regret purchase probability vanishes. The critical price equals the gain from a majority vote under a symmetric mixture of extremal priors. It decreases at exactly four batch increments, although an extra pair can always be discarded. We identify four disjoint price intervals on which the purchase regime changes three times with batch size. Elsewhere it changes at most once. Between the critical price and the maximum gross gain, demand vanishes at linear order. A local expansion near the upper endpoint gives the sign of the quadratic correction for each interior maximizer.
\end{abstract}
\section{An extra pair can reverse demand}
Consider a fixed price of $0.46$ in units of a misclassification. With ten pairs of observations, optimal purchase probabilities approach zero as the known mean approaches zero. With eleven pairs they stay bounded away from zero. With twelve they again approach zero, and with thirteen they stay positive in the limit inferior. At each of these sizes some admissible prior makes purchase strictly worthwhile for an oracle.
\begin{center}
\includegraphics[width=.94\linewidth]{thresholds.pdf}

\parbox{.94\linewidth}{\small\textbf{Figure 1.} The solid curve gives the threshold for purchase in the limit. It crosses the dotted price line three times. The dashed curve gives the largest gain available to the oracle before cost. The two curves coincide at 15, 17, 19 and 20.}
\end{center}
The oracle's opportunity improves along with the predictor's. The priors that make an immediate decision most costly can also change with batch size. The distinction between the gain available at each such prior and the gain attainable by one rule across them drives the reversals.
\newpage
\section{The decision problem and the four intervals}
Let $X\sim P$ on $[-1,1]$ with known mean $-s$, $0\le s<1$. Conditional on $X=x$, the target $T$ and all observations are independent, with
\[
 \Pr(T=1\mid x)=(1+x)/2,\quad
 \Pr(Y_i=1\mid x)=x^2,\quad
 \Pr(Z_i=1\mid x)=(2+x)/4,\qquad 1\le i\le h .
\]
The predictor can act immediately or pay $C>0$ once for all $h$ pairs before predicting $T$. Loss is the error indicator plus any price paid. We take $h\ge2$. The oracle knows $P$ but does not observe $X$. It faces the same menu and price.

Write $r(x)$ for the conditional probability of predicting one under a post-purchase rule. Its gross gain over predicting zero is $R_r(P)=\E_P[Xr(X)]$. Let $V(P)=\max_r R_r(P)$. The counts $K=\sum Y_i$ and $J=\sum Z_i$ suffice since ordering conditional on the counts carries no information. Randomization mixes finitely many pure rules. Immediate prediction of zero is optimal among immediate actions. A policy may be represented by its unconditional weights on pure actions, including both immediate decisions. Compactness gives existence of optimizers. With purchase probability $p$ and the best immediate decision, the objective to minimize is
\begin{equation}\label{risk}
 \sup_{P:\E_P X=-s}\left\{[V(P)-C]_+-p(R_r(P)-C)\right\}.
\end{equation}
Let $\underline p_s,\overline p_s$ be the minimum and maximum optimal purchase probabilities. At fixed $h,C$, call the size \emph{active} if $\liminf_{s\downarrow0}\underline p_s>0$ and \emph{inactive} if $\overline p_s\to0$.

Let $P_t$ assign masses $1/(1+t),t/(1+t)$ to $t,-1$ for $0\le t\le1$, and let $W_t$ be its reflection. Write $r_h$ for the majority vote on $Z$ with fair ties. Define
\[
 t_h=\arg\max_{0\le t\le1} V(P_t),\quad L_h=V(P_{t_h}),\quad
 G_h=\frac{t_h}{1+t_h}\big[r_h(t_h)-r_h(-1)\big].
\]
\begin{theorem}\label{main}
The maximizer $t_h$ is unique. A size is active exactly when $C<G_h$ and inactive otherwise. The maximum gross gain $L_h$ over mean-zero priors is nondecreasing. The critical price $G_h$ falls precisely at the steps $k\to k+1$ for $k\in\dd=\{11,13,15,17\}$.

The intervals $I_k=[G_{k+1},G_k)$ for $k\in\dd$ are disjoint. For $C\in I_k$ the active sizes are exactly $\{k\}\cup\{k+2,k+3,\ldots\}$. At every other price the active set is an upper set, possibly empty.
\end{theorem}
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}\toprule
$k$ &11&13&15&17\\\midrule
Included lower endpoint &0.452990&0.467866&0.478456&0.486111\\
Excluded upper endpoint &0.461374&0.474962&0.482700&0.487615\\\bottomrule
\end{tabular}

\small Table 1. Rounded endpoints. The inequalities in Theorem~\ref{main} use exact values.
\end{center}
\newpage
\section{The priors that maximize gross gain}
For any fixed policy it suffices in \eqref{risk} to consider priors on at most two points. Fix a pure oracle action first. The objective becomes the expectation of a continuous function. The upper boundary of the convex hull of its graph at the specified mean has a supporting line. The extreme contact points on this line suffice to attain the maximum. We may then maximize over the finite oracle menu. The argument also applies to $V$ alone.

At mean zero, a nondegenerate two-point prior on $u,-v$ with $u,v>0$ gives
\[
 V(P)=\frac{uv}{u+v}\TV(Q_u,Q_{-v}),
\]
where $Q_x$ denotes the observation law and total variation is half the sum of absolute mass differences. Indeed the two signed weights have equal magnitude, and the best rule takes all positive differences. For $0<d\le1$, the law $Q_{dx}$ can be generated from $Q_x$ by independently retaining each $Y$ success with probability $d^2$ and flipping each $Z$ with probability $(1-d)/2$. This common random transformation contracts total variation by the triangle inequality. Taking $d=\max(u,v)$ and $t=\min(u,v)/d$ gives $V(P)\le dV(P_t)$ by reflection. Since the maximum is positive, any maximizing two-point prior has $d=1$.

For $P_t$ the negative atom has $K=h$ surely. When $K=h$ the likelihood ratio increases with $J$. Thus an optimal rule predicts one when $K<h$ or $J\ge\ell$ for some $\ell\in\{0,\ldots,h+1\}$. Write $B_\ell(x)=\Pr_x(J<\ell)$. We obtain
\begin{align}
 V(P_t)&=\max_\ell \frac{N_\ell(t)}{1+t},&
 N_\ell(t)&=tB_\ell(-1)-t^{2h+1}B_\ell(t).\label{pieces}
\end{align}
Equivalently $V(P_t)=t(1-O(t))/(1+t)$, where the overlap is
\[
 O(t)=4^{-h}\sum_{i=0}^h \binom{h}{i}
 \min\{t^{2h}(2+t)^i(2-t)^{h-i},3^{h-i}\}.
\]

\begin{lemma}\label{shape}
The maximizer $t_h$ is interior exactly for
$\Int=\{2,\ldots,14,16,18\}$. Otherwise $t_h=1$. For $h\in\Int$ the maximizing threshold is unique, its cell choices are strict, and its gain has negative second derivative at $t_h$.
\end{lemma}
\begin{proof}
For $\ell>0$ the numerator in \eqref{pieces} is strictly concave on $(0,1]$. In fact each summand being subtracted is a positive multiple of $f=t^n(2+t)^i(2-t)^{h-i}$ with $n=2h+1$. We have $tf'/f\ge n-h$ and $t^2(\log f)''\ge-n-h$. Hence $t^2f''/f\ge h(h-1)>0$. The derivative numerator $(1+t)N_\ell'-N_\ell$ decreases strictly. At an interior stationary point the second derivative of the quotient is $N_\ell''/(1+t)<0$.
\newpage
For $h\ge40$, termwise comparison gives $O(t)\ge t^{3h}O(1)$ since $(2+t)/3\ge t$ and $2-t\ge1$. Bounding each minimum by the geometric mean gives $O(1)\le(\sqrt3/2)^h$. Thus
\[
 V(P_1)-V(P_t)\ge\frac{1-t}{1+t}
 \left(\frac{1-O(1)}2-3hO(1)\right).
\]
Here $1-t^{3h}\le3h(1-t)$. The bracket is positive because $241^2(3/4)^{40}<1$ and successive ratios of $(6h+1)(\sqrt3/2)^h$ are at most $(247/241)\sqrt3/2<1$.

For $2\le h\le39$, the rational comparisons in Section~\ref{cert} isolate one winning interior threshold for each $h\in\Int$ and certify a strict endpoint maximum otherwise. At an interior winner, a tie at $K=h$ would give another threshold with the same value. Every $K<h$ cell has strictly positive mass from the positive atom alone.
\end{proof}

\section{Why the threshold is a majority gain}
Put $t=t_h$, $P=P_t$, $W=W_t$, $G=G_h$ and $L=L_h$. Among priors with at most two atoms and mean zero, only $P,W$ maximize $V$, allowing $P=W$. Under their symmetric mixture, conditional on each nonzero magnitude the two signs are equally probable. The $Y$ count gives no sign information at fixed magnitude. The likelihood difference for $J=i$ has the sign of $2i-h$, the same for every magnitude. Thus
\begin{equation}\label{pool}
 V((P+W)/2)=R_{r_h}(P)=R_{r_h}(W)=G.
\end{equation}
For $t<1$ every cell occurs and all choices off ties are strict. The oracle for $P$ chooses one even at $K<h,J=0$, unlike majority, so $G<L$. For $t=1$ we have $G=L$.

The distinction between $G$ and $L$ explains how the order can reverse. In particular, $r_{2n}(x)=r_{2n-1}(x)$ for every $x$. To see this, discard a uniformly chosen observation from an even sample. A strict majority survives, and a tie becomes a fair choice. Thus the function
\[
 z\longmapsto \frac{z}{1+z}\big[r_{2n}(z)-r_{2n}(-1)\big]
\]
is the same for the two sizes and is strictly increasing on $[0,1]$. A drop from $2n-1$ to $2n$ occurs exactly when $t_{2n}<t_{2n-1}$. For example, the maximizing positive atom shifts from about $0.9864$ to $0.9606$ when the twelfth pair is added.

At $s=0$, immediate action incurs worst regret $[L-C]_+$. If $C<G$, majority has strictly positive net gain near both maximizing priors. On the complement of these neighborhoods in the compact set of mean-zero priors with at most two atoms, immediate regret is uniformly below $L-C$. Mixing in purchase with a sufficiently small positive probability strictly improves the worst regret, since the change elsewhere is at most $p(1+C)$ in absolute value.

For $G\le C<L$, averaging the two regrets at $P,W$ and using \eqref{pool} gives a lower bound $L-C+p(C-G)$. Immediate action attains the minimum and $p=0$ is necessary if $C>G$. For $C\ge L$, the point mass at zero forces regret $pC$ and immediate action has zero worst regret.
\newpage
\subsection*{At the threshold and near zero mean}
Write $D_s(\pi)$ for the worst regret of a policy, including its immediate action. Suppose $C=G<L$, so $t$ is interior. Let $f(z)=N_\ell(z)/(1+z)$ for the winning threshold at $t$ and $g(z)=z[r_h(z)-r_h(-1)]/(1+z)$. For any policy buying with probability $p$,
\[
 D_0(\pi)\ge f(z)-C+p(C-g(z))\qquad(0<z<1).
\]
Indeed, average the regrets at $P_z,W_z$ against the threshold and its reflection. The predictor's average gross gain conditional on buying is at most $g(z)$ by the same majority argument as in \eqref{pool}. This comparison allows arbitrary randomized rules.

Since $f'(t)=0$ and $g'(t)>0$, there are $a_0,b_0>0$ such that for all sufficiently small $v\ge0$,
\[
 f(t-v)\ge L-a_0v^2,\qquad g(t-v)\le G-b_0v .
\]
Here strict positivity of $g'(t)$ follows from $r_h'(t)\ge0$ and $r_h(t)>r_h(-1)$. Choose $\epsilon>0$ small enough that both bounds hold up to $\epsilon$ and $c=\epsilon(b_0-a_0\epsilon)>0$. Taking $v=\epsilon p$ proves
\begin{equation}\label{quad}
 D_0(\pi)\ge L-C+cp^2 .
\end{equation}
This forces $p=0$ at equality and gives a quantitative bound for nearby means.

For every policy, $|D_s(\pi)-D_0(\pi)|\le2s$. Map a mean-zero prior $Q$ to $(1-s)Q+s\delta_{-1}$, and a mean-$(-s)$ prior $P'$ to $(P'+s\delta_1)/(1+s)$. For a fixed pair of actions the cost difference is constant and the conditional error difference lies in $[-1,1]$. Each transformation thus changes expected loss differences by at most $2s$. Maximizing over oracle actions and priors gives the bound. Continuity on the policy simplex now implies that all limit points of optimal policies are optimal at zero. This proves the claimed dichotomy. Moreover, if $\pi_s$ is optimal then
\[
 D_0(\pi_s)\le \min_\pi D_0(\pi)+4s.
\]

\subsection*{Ordering the thresholds}
An additional pair can be ignored for any fixed prior, so maximizing gross gain over mean-zero priors gives a nondecreasing $L_h$. For $h\ge19$, $G_h=L_h=r_h(1)-1/2$. Adding a trial to $2n$ changes success probability by the tie probability times $3/4-1/2>0$.

For the finite range the certificate below gives strict increases up to $h=19$ except for the four stated drops. In addition, for $k\in\dd$ it verifies
\[
 G_{k-1}<G_{k+1}<G_k<G_{k+2},\qquad G_k<G_{k+3}\quad(k<17).
\]
Thus all thresholds before $k$ lie below $G_{k+1}$ and all from $k+2$ onward exceed $G_k$. A transition from active to inactive occurs precisely for $C\in I_k$. These intervals are disjoint. This completes the proof of Theorem~\ref{main}.
\newpage
\section{A local expansion for interior maxima}
We first compute a local expansion on a sufficient price interval near $L$ for $h\in\Int$. A price comparison then gives the order of vanishing throughout $G<C<L$. Neither argument is needed for the four reversals.

Fix such an $h$ and the winning threshold $\ell$. Use $A(x)$ for the gross gain of that rule conditional on $X=x$ and $B(x)$ for the gain of its reflection. Set
\[
 A(x)=x[1-x^{2h}B_\ell(x)],\quad B(x)=x+A(-x),\quad
 a=-A(-1),\quad b=A(1).
\]
Define two polynomials, with removable singularities filled in, by
\[
 H(z)=\frac{A(z)+a}{1+z},\qquad D(z)=\frac{b-A(-z)}{1+z}.
\]
Write $m=H(t)$, $j=D(t)$, $F=L-b+j$ and $e=\operatorname{sign}(1-2m)$, where $t=t_h$. Then $L=m-a$, and $F=L-\E_W A(X)>0$ by the strict optimality of the reflected rule at $W$. The two rules disagree for $K<h$. Put
\[
 \rho_*=\left[1+\left(\frac{2+t}{2-t}\right)^h\right]^{-1},
 \qquad C_* = L-F\rho_* .
\]
\begin{theorem}\label{local}
For $h\in\Int$ and fixed $C_*<C<L$, the optimal purchase probability is unique for all sufficiently small $s>0$. It satisfies
\[
 p(s)=\alpha s-\beta s^2+O(s^3),\qquad
 \alpha=\frac{e(1-2m)}F,\quad
 \beta=\frac{e(j-m)\alpha+\kappa\alpha^2}{F},\quad
 \kappa=-\frac{D'(t)^2}{2H''(t)}.
\]
Here $\alpha>0$. Both $e$ and $\beta$ are negative for $h=11,13$ and positive otherwise. In each case $G<C_*<L$.
\end{theorem}
\begin{proof}
On $[0,1]$, $H-a=N_\ell/(1+z)$. On the negative side $A(-y)\le-ay$ for $0\le y\le1$, since $y^{2h} B_\ell(-y)$ is increasing. Indeed each summand has logarithmic derivative at least $h/y$ for $y>0$. Thus $H(-y)\le a$ by continuity. The maximizer of $H$ on $[-1,1]$ is uniquely $t$, with $H''(t)<0$.

Write $M(q)=\max_{[-1,1]}(H+qD)$. The implicit function theorem and a strict gap outside a neighborhood of $t$ give a unique analytic maximizer $t(q)$ for small $q$. Differentiating its stationarity equation gives $t'(0)=-D'(t)/H''(t)$ and $M(q)=m+jq+\kappa q^2+O(q^3)$.
\newpage
If $e=-1$, replace $X,Z_i,T$ by $-X,1-Z_i,1-T$ and complement the prediction. Errors and purchase costs are unchanged. In either orientation the mean is now $-u$, $u=es$, and the best immediate gain is $d=\max(0,-u)$. Put $T_u=(1-u)m-a$. Multiplying the inequalities defining $m$ and $M(q)$ by $1+x$ and $1-x$ respectively, the latter at $z=-x$, yields
\[
 \max \E A(X)=T_u,\qquad
 \max \E[B(X)-qA(X)]=1-a-qb+(1+u)(M(q)-1).
\]
The maxima over priors of mean $-u$ are attained on $\{-1,t\}$ and $\{1,-t(q)\}$ respectively, with weights matching the mean. Call the priors $P_u^+$ and $P_{u,q}^-$. The contact equalities follow at both atoms in each case.

Buy rule $A$ with probability $p$ and otherwise take the best immediate action. The two worst regrets against $A,B$ are respectively $(1-p)(T_u-C-d)$ and $1-a-pb+(1+u)(M(p)-1)-(1-p)(C+d)$. Equating them gives
\begin{equation}\label{eq}
 p(T_u-b)+(1+u)(M(p)-m)=(1-2m)u .
\end{equation}
The derivative of the left side in $p$ at the origin is $F>0$. The implicit function theorem gives an analytic solution. The terms of degree at most two on the left are $Fp+(j-m)up+\kappa p^2$, which give the stated coefficients. The signs are certified in Section~\ref{cert}. The common regret is $(1-p)(T_u-C-d)$, tending to $L-C>0$. At zero no other pure purchase rule on counts attains $L$ since the only maximizing two-point priors are $P,W$, with strict cell choices. The finite gap persists by the prior transformations of Section~4 and continuity in $p$. The immediate comparator gives at most $p(1+C)$.

For a matching lower bound, weight $P_{u,p}^-$ by
\[
 \rho=\frac{T_u-C-d}{T_u-b+(1+u)D(t(p))}
\]
and $P_u^+$ by $1-\rho$. Since $\E_{P_{u,p}^-} A(X)=b-(1+u)D(t(p))$, the mixture makes the net gain from buying $A$ equal to $d$. The limiting weight is $(L-C)/F\in(0,\rho_*)$. At zero mean, for $K<h$ only the interior atoms contribute. In cell $J=i$ the magnitude ratio of the negative contribution from $W$ to the positive one from $P$, before mixing, is $((2+t)/(2-t))^{h-2i}$. The first tie occurs at $i=0$ and weight $\rho_*$. For $K=h$, Section~\ref{cert} verifies that every choice remains strict up to and including $\rho_*$. Thus for small $s$ the unique best purchase rule under the mixture is $A$.

Every policy's worst regret dominates its weighted regret against the two specified prior and comparator pairs. Our policy minimizes this weighted regret and equalizes both terms. Equality requires the same conditional purchase rule whenever buying, and equal regrets. With the two priors fixed the regret difference is affine in the competing purchase probability with slope of magnitude tending to $F$. Hence the purchase probability is unique.
\end{proof}
\newpage
\section{Demand between the two prices}
\begin{theorem}\label{rates}
For a fixed inactive size and price, every optimal purchase probability $p_s$ satisfies
\[
\begin{array}{ll}
 c_1 s\le p_s\le c_2\sqrt{s} & C=G<L,\\
 p_s=\Theta(s) & G<C<L,\\
 p_s=0\text{ for every }0\le s<1 & C\ge L .
\end{array}
\]
In the first two lines $s>0$ is sufficiently small and the positive constants may depend on $h,C$.
\end{theorem}
\begin{proof}
The inequality $D_0(\pi_s)\le\min D_0+4s$ and the lower bounds in Section~4 give $cp_s^2\le4s$ at $C=G<L$ and $(C-G)p_s\le4s$ at $G<C<L$. For $C\ge L$ we have the stronger bound $V(P)\le(1-s)L$ for every admissible prior. Indeed, it suffices to check two atoms. For support $\{u,-v\}$ with $u>0$ and $v\ge s>0$, the law of mean $-s$ equals
\[
 (1-s/v)Q+(s/v)\delta_{-v},
\]
where $Q$ has the same available support and mean zero. Every purchase rule has nonpositive gross gain at $-v$, so $V(P)\le(1-s/v)L\le(1-s)L$. Nonpositive support gives zero, and $s=0$ follows by definition. Immediate prediction has zero worst regret. The point mass at $-s$ forces regret at least $p_sC$.

For the lower bound fix $G\le C<L$ and choose a second fixed price $C'$ with $\max(C,C_*)<C'<L$. This is an interior case since $G<L$. Write $\pi,\pi'$ for optimal policies at these two prices with probabilities $p,p'$. Both probabilities tend to zero. At either price $b\in\{C,C'\}$ and for either policy $\eta$ with purchase probability $q$, worst regret for small $s>0$ equals
\[
 U_s(\eta)-(1-q)b,\qquad
 U_s(\eta)=\sup_{\E_P X=-s}\{V(P)-qR_{r_\eta}(P)\}.
\]
Indeed both policies use the best immediate prediction when declining. The displayed expression, obtained by restricting the oracle to purchase, tends to $L-b>0$ by the prior transformations and $|qR_{r_\eta}|\le q$. The immediate comparator gives at most $q(1+b)$, which tends to zero. The formula thus holds also when evaluating each policy at the other price.

Optimality at $C$ gives $U_s(\pi)+pC\le U_s(\pi')+p'C$. At $C'$ the inequality reverses with the prices replaced. Adding yields $(p-p')(C'-C)\ge0$. By Theorem~\ref{local}, $p'\ge\alpha s/2$ for small positive $s$. This proves the lower bound uniformly over all optimizers.
\end{proof}
This argument compares prices at fixed batch size. It is compatible with the reversals in Theorem~\ref{main}, which compare sizes at fixed price. It gives no common small-mean range for prices approaching $G$ or $L$ with $s$.
\newpage
\section{Finite certificate and reproducibility}\label{cert}
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$h$&$\ell$&$t_h$&$G_h$&$L_h$&$\alpha$&$\beta$&$L_h-C_*$\\\midrule
2 & 2 & $0.702910$ & $0.175727$ & $0.332217$ & $0.498220$ & $0.339567$ & $7.91\times10^{-2}$\\
3 & 3 & $0.715521$ & $0.250512$ & $0.372111$ & $0.401572$ & $0.163715$ & $5.35\times10^{-2}$\\
4 & 3 & $0.820440$ & $0.285803$ & $0.396404$ & $0.246095$ & $0.205159$ & $1.27\times10^{-2}$\\
5 & 4 & $0.809362$ & $0.329445$ & $0.415134$ & $0.262753$ & $0.162773$ & $7.11\times10^{-3}$\\
6 & 4 & $0.880290$ & $0.355304$ & $0.428319$ & $0.165488$ & $0.158357$ & $1.42\times10^{-3}$\\
7 & 5 & $0.863552$ & $0.381401$ & $0.438572$ & $0.196806$ & $0.151346$ & $7.64\times10^{-4}$\\
8 & 5 & $0.917091$ & $0.400956$ & $0.448014$ & $0.127502$ & $0.138058$ & $1.40\times10^{-4}$\\
9 & 6 & $0.899244$ & $0.416571$ & $0.453636$ & $0.157018$ & $0.139258$ & $7.59\times10^{-5}$\\
10 & 6 & $0.942212$ & $0.431766$ & $0.461370$ & $0.106313$ & $0.133677$ & $1.28\times10^{-5}$\\
11 & 6 & $0.986397$ & $0.461374$ & $0.466097$ & $0.006577$ & $-0.003967$ & $8.90\times10^{-7}$\\
12 & 7 & $0.960552$ & $0.452990$ & $0.470933$ & $0.094238$ & $0.148976$ & $1.10\times10^{-6}$\\
13 & 7 & $0.997536$ & $0.474962$ & $0.475725$ & $0.001000$ & $-0.000523$ & $2.03\times10^{-8}$\\
14 & 8 & $0.974586$ & $0.467866$ & $0.478039$ & $0.089706$ & $0.211763$ & $8.69\times10^{-8}$\\
16 & 9 & $0.985704$ & $0.478456$ & $0.483471$ & $0.097206$ & $0.491741$ & $5.87\times10^{-9}$\\
18 & 10 & $0.994753$ & $0.486111$ & $0.487722$ & $0.157497$ & $4.510430$ & $2.55\times10^{-10}$\\
\bottomrule
\end{tabular}

\parbox{.96\linewidth}{\small\textbf{Table 2.} Interior cases. Values are rounded for display. For 18 pairs the certified interval is about $2.55\times10^{-10}$ wide. We make no claim that this is the largest interval of validity.}
\end{center}
All finite comparisons use rational arithmetic. The following instructions specify the certificate without requiring external data. In each bisection start with $[0,1]$. If the derivative numerator at the midpoint is positive, replace the left endpoint. Otherwise replace the right endpoint. Use the final left endpoint as the proposed contact.

\textbf{Tangents.} For each $2\le h\le39$ and $1\le\ell\le h+1$, propose a dyadic contact $y_\ell\in[0,1]$ by bisection of the derivative numerator. Use 48 steps with integer sign tests after clearing positive denominators. Evaluate all proposed gains as fractions. For an interior winner take $b_0$ to be the largest proposed gain. For each competing numerator $N$ with proposed contact $y$, check
\[
 N(y)-yN'(y)< b_0,\qquad N(y)+(1-y)N'(y)<2b_0.
\]
Concavity places the entire graph below its tangent. For an endpoint winner take $b_0=(1-O(1))/2$ and check all thresholds, allowing equality on the right and using $y=1$ for a threshold attaining $b_0$ there. The zero threshold has zero gain. These tests exclude every competing maximizer in the interior case and every $t<1$ in the endpoint case. The winning interior derivative numerator changes sign within $10^{-10}$ on either side of its proposed contact.

\newpage
\textbf{Cells and coefficients.} For each interior winner and $K=h$, remove the common positive factor to write the signed cell gains under $P,W$ as $b_i,-b_{h-i}$, where
\[
 b_i=t^{2h}(2+t)^i(2-t)^{h-i}-3^{h-i}.
\]
For $\sigma_i=1$ if $i\ge\ell$ and $-1$ otherwise, the initial root bracket certifies
\[
 \sigma_i b_i>0,\qquad
 \sigma_i\left[b_i-\left(\frac{2-t}{2+t}\right)^h b_{h-i}\right]>0.
\]
These are exactly the checks at weights zero and $\rho_*$. The sign at intermediate weights follows by linearity.

For the chosen threshold, 90 exact bisections on $[0,1]$ enclose $t$. Derivatives use $B_\ell'(x)=-(h/4)\Pr\{\operatorname{Bin}(h-1,(2+x)/4)=\ell-1\}$, by telescoping the differentiated sum. At the root $H''(t)=A''(t)/(1+t)$ and $D'(t)=(A'(-t)-j)/(1+t)$. Rational interval arithmetic checks the signs in Theorem~\ref{local} and the ordering in Theorem~\ref{main}. For display, bound each interval outward on the $10^{-16}$ grid before checking the rounding in Tables 1 and 2.

\paragraph{Checking the example.}
The same rational bounds imply $G_{12}<0.46<G_{11}$ and $0.46<L_{10}$. The ordering proved above gives the four regimes in Figure~1. The interval comparison uses a fixed price throughout. The small-mean result is pointwise in batch size, so it makes no assertion about a joint limit in which $h$ grows with $1/s$.

\newpage
\section{Relation to earlier work and scope}
Parmigiani \cite{par} and Sadler \cite{sad} discuss when minimax criteria assign positive value to information. In the present model both parties can decline the experiment. Epanomeritakis and Viviano \cite{ev} compare acting now with waiting for evidence against a benchmark that knows the policy effect. Here the oracle still faces uncertainty about the latent draw. The batch size is exogenous, unlike the sequential allocation and stopping problem in Adusumilli \cite{adu}.

The experiment specializes the moment model of Sadahiro \cite{prior} to one known moment and signal $g(x)=x/2$. That work studies worst regret uniformly over batch sizes as more moments become available. We hold the information about the prior to one mean and classify the optimizing action across batch sizes. The parity thresholds depend on the specified observation laws. We have not established their persistence under other signals. Theorem~\ref{rates} gives the order on the open interval $G_h<C<L_h$. The sharp order at $C=G_h<L_h$ and the limiting purchase level for every active size remain open here.

\small
\textbf{AI disclosure.} Generative AI developed the mathematical analysis, drafted the manuscript and generated the verification code. The finite certificate checks rational inequalities. It does not formally verify the analytic arguments.


\begin{thebibliography}{9}
\bibitem{adu} K. Adusumilli (2026).
\href{https://academic.oup.com/restud/article-abstract/93/1/1/8105820}{How to sample and when to stop sampling: The generalised Wald problem and minimax policies}.
\emph{Review of Economic Studies} 93, 1--34.
\bibitem{ev} A. Epanomeritakis and D. Viviano (2026).
When is statistical evidence strong enough? Using hypothesis tests to value data collection.
\href{https://arxiv.org/abs/2609.09544}{arXiv:2609.09544}.
\bibitem{par} G. Parmigiani (1992).
\href{https://doi.org/10.1007/BF00133643}{Minimax, information and ultrapessimism}.
\emph{Theory and Decision} 33, 241--252.
\bibitem{sad} E. Sadler (2015).
\href{https://doi.org/10.1007/s11238-014-9442-3}{Minimax and the value of information}.
\emph{Theory and Decision} 78, 575--586.
\bibitem{prior} A. Sadahiro (2026).
Sharp moment requirements for binary prediction with optional batch observations.
\href{https://hexagonmath.org/2612.02659v1}{Hexagon preprint 2612.02659v1}.
\end{thebibliography}
\end{document}